\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={The sharp commutator inequality holds for all Bernstein functions, but not for all smooth concave functions: on two conjectures of Herrera},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}

\newcommand{\RR}{\mathbb R}
\newcommand{\CC}{\mathbb C}
\newcommand{\BH}{B(H)}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\EE}{\mathbb E}
\newcommand{\nn}[1]{\lvert\mkern-1.5mu\lvert\mkern-1.5mu\lvert#1\rvert\mkern-1.5mu\rvert\mkern-1.5mu\rvert}

\title{The sharp commutator inequality holds\\ for all Bernstein functions,\\ but not for all smooth concave functions:\\ on two conjectures of Herrera}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 3 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Let \(a\) and \(b\) be positive bounded operators on a Hilbert space, and let \(f\ge0\) be a concave function on \([0,\infty)\) with \(f(0)=0\) and a convex derivative, for example a Bernstein function. We prove that
\[
\nn{f(a)x-xf(b)}\le\nn x\,f\Bigl(\frac{\nn{ax-xb}}{\nn x}\Bigr)
\]
for every operator \(x\ne0\) and every unitarily invariant norm. For every \(f\) there is equality for some \(2\times2\) matrices. In particular \(\|\ee^{-A}-\ee^{-B}\|\le1-\ee^{-\|A-B\|}\) for positive self-adjoint operators \(A\) and \(B\) with a bounded difference. For the powers \(t^\theta\) the inequality had been conjectured by Pedersen and for all operator monotone functions by Herrera, and it was proved recently. For functions like \(1-\ee^{-t}\) it is a newer conjecture of Herrera.

Herrera also conjectured the inequality for all increasing concave functions that are operator Lipschitz away from~\(0\). This is not true in general. For the functions \(t(1+t^k)^{-1/k}\), \(k>0\), we prove that the inequality holds if and only if \(k\le2\). If \(k>2\), it fails for some positive \(2\times2\) matrices and the operator norm. For operator monotone functions there is another inequality, \(\nn{f(a)-f(b)}\le\nn{f(|a-b|)}\), which is due to Ando. It is false for \(1-\ee^{-t}\) and the trace norm. For operators with a given finite spectrum the question is decided by a semidefinite program.
\end{abstract}

\section{Introduction}

\subsection{The results}

Let \(H\) be a Hilbert space and let \(\nn\cdot\) be the operator norm on \(\BH\) or another unitarily invariant norm, see Section~\ref{s:norms}. For a continuous function \(f\colon[0,\infty)\to[0,\infty)\) with \(f(0)=0\) we ask whether
\begin{equation}\label{e:main}
\nn{f(a)x-xf(b)}\le\nn x\,f\Bigl(\frac{\nn{ax-xb}}{\nn x}\Bigr)
\end{equation}
for all positive operators \(a,b\in\BH\) and all \(x\ne0\) with \(\nn x<\infty\). If it is true, it is the best possible inequality of this kind. For let
\begin{equation}\label{e:example}
a=b=\begin{pmatrix}0&0\\0&N\end{pmatrix},\qquad x=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\end{equation}
Then \(ax-xb\) is \(N\) times a unitary matrix, and \(f(a)x-xf(b)\) is \(f(N)\) times the same matrix. So both sides of \eqref{e:main} are \(f(N)\nn x\).

A \emph{Bernstein function} is a function of the form
\begin{equation}\label{e:bernstein}
f(t)=\alpha+\beta t+\int_{(0,\infty)}(1-\ee^{-st})\dd\mu(s)\qquad(t\ge0)
\end{equation}
with \(\alpha,\beta\ge0\) and a positive measure \(\mu\) for which \(\int\min(1,s)\dd\mu(s)<\infty\). Equivalently, \(f\) is continuous and nonnegative on \([0,\infty)\), and its derivative on \((0,\infty)\) is completely monotone \cite[Theorem~3.2]{SSV12}.

\begin{maintheorem}\label{thm:A}
Every Bernstein function \(f\) with \(f(0)=0\) satisfies \eqref{e:main} for every unitarily invariant norm.
\end{maintheorem}

The nonnegative operator monotone functions on \([0,\infty)\) are Bernstein functions, and they are a small part of them \cite[Chapters~6 and~12]{SSV12}. For example \(1-\ee^{-t}\) and \(1-\ee^{-\sqrt t}\) are not operator monotone.

\begin{maincorollary}\label{cor:B}
Let \(A\) and \(B\) be positive self-adjoint operators on \(H\), which may be unbounded, and let \(x\in\BH\), \(x\ne0\), map the domain of \(B\) into the domain of~\(A\). Let \(Ax-xB\) be bounded on the domain of \(B\), and let \(N\) be its norm. Then \(f(A)x-xf(B)\) is also bounded on the domain of \(B\), and
\[
\|f(A)x-xf(B)\|\le\|x\|\,f\bigl(N/\|x\|\bigr)
\]
for every Bernstein function \(f\) with \(f(0)=0\). For example \(\|\ee^{-A}-\ee^{-B}\|\le1-\ee^{-\|A-B\|}\) if \(A\) and \(B\) have the same domain and \(A-B\) is bounded.
\end{maincorollary}

A Bernstein function is concave, and its derivative is convex. These two properties are enough.

\begin{maintheorem}\label{thm:convex}
Let \(f\colon[0,\infty)\to[0,\infty)\) be continuous and concave with \(f(0)=0\), and let \(f\) be differentiable on \((0,\infty)\) with a convex derivative. Then \(f\) satisfies \eqref{e:main} for every unitarily invariant norm.
\end{maintheorem}

An example is the function that is \(2t-t^2\) for \(t\le1\) and \(1\) for \(t\ge1\). All functions in the theorem come from this one and from \(f(t)=t\) by scaling and integration. Theorem~\ref{thm:convex} contains Theorem~\ref{thm:A}, but the proof of Theorem~\ref{thm:A} is much shorter, and we give it first.

The next theorem shows that smoothness and concavity alone are not enough for \eqref{e:main}, and that the derivative need not be convex.

\begin{maintheorem}\label{thm:C}
Let \(k>0\) and \(f_k(t)=t(1+t^k)^{-1/k}\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item If \(k\le2\), then \(f_k\) satisfies \eqref{e:main} for every unitarily invariant norm.
\item If \(k>2\), then there are positive matrices \(a,b\in M_2(\CC)\) and a matrix \(x\in M_2(\CC)\) for which \eqref{e:main} is false for \(f_k\) and the operator norm.
\end{enumerate}
\end{maintheorem}

All \(f_k\) are increasing and concave, since \(f_k'(t)=(1+t^k)^{-1-1/k}\). For \(k\le1\) they are operator monotone. For \(1<k\le2\) Theorem~\ref{thm:convex} does not apply to them, because \(f_k'\) is concave near~\(0\). Part (a) also holds for \(\arctan t\), see Remark~\ref{r:arctan}. Part (b) is a case of the following necessary condition.

\begin{maintheorem}\label{thm:D}
Let \(f\colon[0,\infty)\to[0,\infty)\) be continuous with \(f(0)=0\), and let \(f(t)=ct-gt^p+o(t^p)\) for \(t\to0\), where \(c,g>0\) and \(p>3\). Then \eqref{e:main} is false for the operator norm and some \(a,b,x\in M_2(\CC)\) with \(a,b\ge0\).
\end{maintheorem}

For numbers \(a\) and \(b\) inequality \eqref{e:main} implies that \(f\) is subadditive, and so \(f(t)\le f'(0)t\). Together with Theorem~\ref{thm:D} this shows: if a smooth function \(f\) satisfies \eqref{e:main}, then \(f''(0)<0\), or \(f''(0)=0\) and \(f'''(0)<0\), or all derivatives of \(f\) of order at least \(2\) vanish at~\(0\).

For nonnegative operator monotone functions \(f\) there is a second inequality,
\begin{equation}\label{e:second}
\nn{f(a)x-xf(b)}\le\nn{f(|ax-xb|)}\qquad\text{if }\|x\|\le1\text{ in the operator norm}.
\end{equation}
For the operator norm \eqref{e:main} and \eqref{e:second} say the same. For other norms none of them contains the other, and for Bernstein functions \eqref{e:second} is in general false, already for \(x=1\), the trace norm \(\|\cdot\|_1\) and \(2\times2\) matrices.

\begin{maintheorem}\label{thm:E}
Let \(f\colon[0,\infty)\to[0,1)\) be continuously differentiable with \(f(0)=0\) and \(\lim_{t\to\infty}f(t)=1\), and suppose that \(\|f(a)-f(b)\|_1\le\Tr f(|a-b|)\) for all positive \(a,b\in M_2(\CC)\). Then
\[
t\,f'(t)\le2f(t)\bigl(1-f(t)\bigr)\qquad(t>0),
\]
and \(t^2(1-f(t))\) does not tend to \(0\) for \(t\to\infty\). So \eqref{e:second} is false for \(f(t)=1-\ee^{-t}\).
\end{maintheorem}

\subsection{What was known}

Olsen and Pedersen \cite{OP89} needed estimates of this kind for lifting problems in \(C^*\)-algebras. Pedersen \cite{Ped93} conjectured \eqref{e:main} for the powers \(t^\theta\), \(0<\theta<1\), and the operator norm, and proved it with an additional factor \(\frac54\) (quoted after \cite{Her23}). Herrera \cite{Her23} conjectured it for all nonnegative operator monotone functions and all unitarily invariant norms, and proved it with the factor \(1.01975\). For the operator norm Colbrook \cite[Theorem~1.5]{Col26} proved it without a factor in November 2026. For all unitarily invariant norms it was proved in \cite{Cla26}, where one also finds more on the history of the question. Herrera has verified the proof in \cite[Section~2]{Cla26} and explains it in a series of videos \cite{Her27}. At the end of the part on generalizations \cite{Her27b} he states two conjectures:
\begin{enumerate}[label=(\arabic*)]
\item The inequality holds for the functions \(\int(1-\ee^{-st})\dd\mu(s)\).
\item It holds for all positive, increasing and concave functions that are operator Lipschitz on \([\varepsilon,\infty)\) for every \(\varepsilon>0\).
\end{enumerate}
Theorem~\ref{thm:A} proves the first conjecture. By Theorem~\ref{thm:convex} the second one is true for functions with a convex derivative. Theorem~\ref{thm:C} (b) shows that it is not true in general. For if \(k\ge3\) is an integer, then \(f_k\) is operator Lipschitz even on all of \([0,\infty)\): its derivative is the restriction of a function on \(\RR\) that is the Fourier transform of an integrable function. Herrera leaves open how smooth \(f\) has to be. These functions \(f_k\) are real analytic on \([0,\infty)\), and so no condition of smoothness is enough.

For \(x=1\) and operator monotone \(f\) inequality \eqref{e:main} for the operator norm is due to Kittaneh and Kosaki \cite{KK87}. Ando \cite{And88} proved \eqref{e:second} for \(x=1\) and these functions, and Audenaert and Aujla \cite{AA07} showed that it is not true for all concave functions. For general \(x\) Bhatia and Kittaneh \cite{BK97} proved \eqref{e:second} with an additional factor \(\frac54\) and asked whether it can be omitted, see \cite[p.~2]{Laz26}. Herrera conjectured that it can \cite[Conjecture~1.8]{Her23}. This was proved for the powers and the logarithm by Lazarevi\'c \cite{Laz26} and in \cite{Cla26}, and for all nonnegative operator monotone functions by Hao \cite{Hao27}. For Bernstein functions and generators \(-A\), \(-B\) of contraction semigroups on a Banach space Mirotin \cite[Theorem~1]{Mir17} proved
\[
\|f(A)-f(B)\|\le\frac{2\ee}{\ee-1}\,f\bigl(\tfrac12\|A-B\|\bigr) .
\]
A Bernstein function need not be operator monotone. For \(0\le b\le a\) one only has \(f(a)\ge\kappa f(b)\), with the best constant \(\kappa=0.7701\ldots\) for all Bernstein functions \cite[Theorem~6.2]{Erc26}. So it is not obvious that no factor is needed in \eqref{e:main}.

In the language of Aleksandrov and Peller \cite{AP12} and of Herrera, Theorem~\ref{thm:A} says for the operator norm that the commutator modulus of continuity of a Bernstein function on \([0,\infty)\) is the function itself. For general concave functions there are estimates with additional factors \cite[Section~8]{AP11}. We have not found Theorems \ref{thm:A}, \ref{thm:convex}, \ref{thm:C}, \ref{thm:D} and~\ref{thm:E} or Corollary~\ref{cor:B} in the literature.

\subsection{The idea of the proofs}

In \cite{Cla26} the inequality for \(t/(1+t)\) is proved with the semigroup of the functions \(t/(1+st)\), \(s\ge0\): one has to control the infinitesimal step \(a\mapsto a-ha^2\). Herrera suggested to do the same for \(1-\ee^{-t}\). This is not possible with its own semigroup under composition, whose first step increases some commutators \cite[FOR\_WHICH\_FUNCTIONS]{Rec27}. We use another path to the exponential function. Let \(u=\ee^{-a/2^n}\) and \(w=\ee^{-b/2^n}\). For large \(n\) the norm of \(ux-xw\) is at most \(2^{-n}\nn{ax-xb}\), and after squaring \(n\) times we arrive at \(\ee^{-a}x-x\ee^{-b}\). So it is enough to control the step from \(u\) to~\(u^2\). What is needed is this: if \(0\le u,w\le1\) and \(\nn x=1\), then
\[
1-\nn{u^2x-xw^2}\ge\bigl(1-\nn{ux-xw}\bigr)^2 .
\]
This is Proposition~\ref{p:step}. We prove it by writing \(u^2x-xw^2\) as a sum of two terms, one of which is small compared with \(ux-xw\), and the other one small compared with~\(x\). If \(\nn{ux-xw}\ge\frac12\), this is easy. In the other case the two terms contain the same auxiliary function as the proof in~\cite{Cla26}.

Theorem~\ref{thm:convex} follows from the case of the function \(1-(1-t)_+^2\), where \(r_+=\max(r,0)\). If \(0\le a,b\le1\), this is again the step from \(u\) to \(u^2\), with \(u=1-a\). For other \(a\) and \(b\) we extend the two terms to spectral values larger than~\(1\). They have to fit together with the old ones only at the two places where the old estimate is an equality, and this leaves enough room.

Part (a) of Theorem~\ref{thm:C} is proved for \(k=2\) with the semigroup of the functions \(t(1+2st^2)^{-1/2}\), whose infinitesimal step is \(a\mapsto a-ha^3\). Here the auxiliary function is \(\max(2-t,0)\). For \(k<2\) the function \(f_k\) is an average of the functions \(t(1+ct^2)^{-1/2}\), \(c\ge0\).

The two auxiliary functions were found with the help of semidefinite programs. In Section~\ref{s:finite} we describe these programs, and a question to which they lead. The programs and an account of how the results were found and checked are in \cite{Rec27}.

This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. Its results have not yet been reviewed and understood in full by a human reader.

\section{Unitarily invariant norms}\label{s:norms}

By a unitarily invariant norm we mean the operator norm on \(\BH\) or a norm that is given by a symmetric gauge function of the singular values \(\sigma_1(y)\ge\sigma_2(y)\ge\cdots\) on an ideal of compact operators; see \cite[Chapter~IV]{Bha97} for matrices. On \(M_n(\CC)\) these are all norms with \(\nn{uyv}=\nn y\) for unitary \(u\) and~\(v\). We use the following facts. We have \(\nn{cyd}\le\|c\|\,\nn y\,\|d\|\). If \(\sigma_1(z)+\dots+\sigma_n(z)\le\sigma_1(y)+\dots+\sigma_n(y)\) for all \(n\), then \(\nn z\le\nn y\). And \(\sigma_1(y)+\dots+\sigma_n(y)\) is the infimum of \(\|y'\|_1+n\|y''\|\) over all \(y',y''\) with \(y=y'+y''\), where \(\|\cdot\|_1\) is the trace norm \cite[Proposition~IV.2.3]{Bha97}.

\begin{lemma}\label{l:schur}
Let \(a,b\in\BH\) be self-adjoint, and let \(l_1,\dots,l_r\) and \(m_1,\dots,m_r\) be real continuous functions on the spectra of \(a\) and \(b\) with \(\sum_il_i^2\le C\) and \(\sum_im_i^2\le C\). Then
\[
\nn{\,\sum_il_i(a)\,y\,m_i(b)}\le C\,\nn y .
\]
\end{lemma}

\begin{proof}
Let \(T(y)\) be the sum. For unit vectors \(\xi,\eta\in H\)
\[
|\langle T(y)\xi,\eta\rangle|\le\sum_i\|y\|\,\|m_i(b)\xi\|\,\|l_i(a)\eta\|\le\|y\|\Bigl(\sum_i\|m_i(b)\xi\|^2\Bigr)^{1/2}\Bigl(\sum_i\|l_i(a)\eta\|^2\Bigr)^{1/2}\le C\|y\| .
\]
The map \(T'(z)=\sum_im_i(b)\,z\,l_i(a)\) has the same property, and \(\Tr(T(y)z)=\Tr(y\,T'(z))\) for \(y\) in the trace class. So \(\|T(y)\|_1\le C\|y\|_1\). If \(y=y'+y''\), then \(\sigma_1(T(y))+\dots+\sigma_n(T(y))\le\|T(y')\|_1+n\|T(y'')\|\le C(\|y'\|_1+n\|y''\|)\). The facts above give the assertion.
\end{proof}

This lemma is the only property of the norm that we need, apart from \(\nn{cyd}\le\|c\|\nn y\|d\|\). So Theorems \ref{thm:A}, \ref{thm:convex} and~\ref{thm:C}~(a) hold for the norm of every \(C^*\)-algebra, and with the same proof for the norms of the spaces \(L^p(M,\tau)\), \(1\le p\le\infty\), of a von Neumann algebra \(M\) with a faithful normal semifinite trace.

If \(y=ax-xb\), then \(a^2x-xb^2=ay+yb\) and \(a^3x-xb^3=a^2y+ayb+yb^2\). We often say that a sum \(\sum_il_i(a)\,y\,m_i(b)\) belongs to the function \(\sum_il_i(s)m_i(t)\) of two variables. So \(a^2x-xb^2\) belongs, as an expression in~\(y\), to the function \(s+t\).

\section{\texorpdfstring{From \(u\) to \(u^2\)}{From u to u\texttwosuperior}}\label{s:step}

\begin{proposition}\label{p:step}
Let \(0\le a\le1\) and \(0\le b\le1\), let \(\nn x<\infty\) and \(y=ax-xb\). Then for all \(\rho\in[0,1]\)
\begin{equation}\label{e:step}
\nn{(2a-a^2)x-x(2b-b^2)}\le2(1-\rho)\,\nn y+\rho^2\,\nn x .
\end{equation}
In particular, if \(\nn x=1\), then \(\nn y\le1\) and \(\nn{(2a-a^2)x-x(2b-b^2)}\le2\nn y-\nn y^2\).
\end{proposition}

With \(u=1-a\) and \(w=1-b\) we have \(ux-xw=-y\) and \(u^2x-xw^2=-((2a-a^2)x-x(2b-b^2))\). So this is the statement on \(u\) and \(u^2\) in the introduction.

The second assertion follows from the first one: \(y=(a-\frac12)x-x(b-\frac12)\) has the norm at most \(\nn x\), and we can take \(\rho=\nn y\). For \(\rho=0\) the first one is clear, because \((2a-a^2)x-x(2b-b^2)=(1-a)y+y(1-b)\).

\begin{proof}[Proof for \(\rho\ge\frac12\)]
Let \(\varphi(t)=2t-t^2-2(1-\rho)t=\rho^2-(\rho-t)^2\). For \(0\le t\le1\) we have \(|\rho-t|\le\rho\), and so \(0\le\varphi(t)\le\rho^2\). Hence
\[
(2a-a^2)x-x(2b-b^2)-2(1-\rho)y=\varphi(a)x-x\varphi(b)=\bigl(\varphi(a)-\tfrac12\rho^2\bigr)x-x\bigl(\varphi(b)-\tfrac12\rho^2\bigr)
\]
has the norm at most \(\rho^2\nn x\).
\end{proof}

For \(0<\rho\le\frac12\) we need an auxiliary function. Let \(q=\sqrt2-1\), so that \(q^{-1}=\sqrt2+1\), and
\[
m(t)=\frac1{1+qt+t^2}\qquad(t\ge0).
\]
Moreover let
\begin{equation}\label{e:functions}
\theta=1-\tfrac{3+\sqrt2}4\rho,\quad\ \nu=\tfrac{1+\sqrt2}2\rho,\quad\ n(t)=1-\sqrt2\,m(t),\quad\ G(t)=1-\rho t+\nu\bigl(\tfrac12-\sqrt2\,m(t)\bigr).
\end{equation}
Since \(\rho\le\frac12\), the number \(\theta\) is positive.

\begin{lemma}\label{l:function}
\begin{enumerate}[label=\textup{(\alph*)}]
\item \(\bigl(q^{-2}t^2+(1-t)^2\bigr)\,m(t)^2\le1\) for \(t\ge0\).
\item \(\theta+\theta^{-1}G(t)^2+\nu\,n(t)^2\le2(1-\rho)\) if \(0<\rho\le\frac12\) and \(0\le t\le1/\rho\).
\end{enumerate}
\end{lemma}

\begin{proof}
Let \(D=1+qt+t^2=1/m(t)\). By expanding both sides one verifies the identities
\begin{align}
D^2-q^{-2}t^2-(1-t)^2&=t(1-t)^2\,(2\sqrt2+t),\label{e:i1}\\
D^2\bigl(2(1-\rho)\theta-\theta^2-G(t)^2-\theta\nu\,n(t)^2\bigr)&=\rho\,t(1-t)^2\,K(t),\label{e:i2}
\end{align}
where
\[
K(t)=2t^2+3qt+(4-2\sqrt2)-\rho\Bigl(t^3+\bigl(\tfrac3{\sqrt2}-\tfrac12\bigr)t^2+\bigl(\tfrac34+\tfrac1{\sqrt2}\bigr)t+\bigl(2-\tfrac1{\sqrt2}\bigr)\Bigr).
\]
Part (a) is clear from \eqref{e:i1}. For (b) we have to show that \(K(t)\ge0\). Since \(\rho t\le1\) and \(\rho\le\frac12\),
\[
K(t)\ge\Bigl(1-\tfrac12\bigl(\tfrac3{\sqrt2}-\tfrac12\bigr)\Bigr)t^2+\Bigl(3q-\tfrac12\bigl(\tfrac34+\tfrac1{\sqrt2}\bigr)\Bigr)t+(4-2\sqrt2)-\tfrac12\bigl(2-\tfrac1{\sqrt2}\bigr),
\]
and the three coefficients are positive: they are larger than \(0.18\), \(0.51\) and \(0.52\).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p:step} for \(0<\rho\le\frac12\)]
Let \(a'=a/\rho\) and \(b'=b/\rho\). The spectra of \(a'\) and \(b'\) lie in \([0,1/\rho]\). Let
\[
z=\rho\,q^{-1}\,m(a')\,y\,m(b').
\]
We show that
\begin{equation}\label{e:two}
\nn z\le\rho^2\,\nn x,\qquad\nn{2y-ay-yb-z}\le2(1-\rho)\,\nn y .
\end{equation}
Since \((2a-a^2)x-x(2b-b^2)=2y-ay-yb\), this gives \eqref{e:step}.

\emph{The first inequality.} Let \(p(t)=q^{-1}t\,m(t)\) and \(r(t)=(1-t)\,m(t)\). Since \(y=\rho(a'x-xb')\) and \(s(1-t)-(1-s)t=s-t\), we have
\[
z=\rho^2\bigl(p(a')\,x\,r(b')-r(a')\,x\,p(b')\bigr).
\]
By Lemma~\ref{l:function} (a) \(p^2+r^2\le1\), and Lemma~\ref{l:schur} gives the inequality.

\emph{The second inequality.} The element \(2y-ay-yb-z\) belongs, as an expression in \(y\), to the function \(2-\rho s-\rho t-\rho q^{-1}m(s)m(t)\). Since \(\rho q^{-1}=2\nu\), we have
\begin{equation}\label{e:kernel}
2-\rho s-\rho t-\rho q^{-1}m(s)m(t)=G(s)+G(t)-\nu\,n(s)n(t).
\end{equation}
So \(2y-ay-yb-z=\sum_{i=1}^3l_i(a')\,y\,m_i(b')\) with
\[
(l_1,l_2,l_3)=\bigl(\theta^{1/2},\,\theta^{-1/2}G,\,\nu^{1/2}n\bigr),\qquad(m_1,m_2,m_3)=\bigl(\theta^{-1/2}G,\,\theta^{1/2},\,-\nu^{1/2}n\bigr).
\]
By Lemma~\ref{l:function} (b) \(\sum_il_i^2=\sum_im_i^2\le2(1-\rho)\) on \([0,1/\rho]\). Now Lemma~\ref{l:schur} gives the second inequality in \eqref{e:two}.
\end{proof}

There is equality in Lemma~\ref{l:function} at \(t=0\) and at \(t=1\). These are the two eigenvalues in the example \eqref{e:example}, divided by~\(N\).

\section{Bernstein functions}\label{s:bernstein}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Both sides of \eqref{e:main} are multiplied by \(|\lambda|\) if \(x\) is replaced by \(\lambda x\). So let \(\nn x=1\), and let \(N=\nn{ax-xb}\).

\emph{Step 1: \(f(t)=1-\ee^{-t}\).} For \(n\ge0\) let \(a_n=1-\exp(-2^{-n}a)\), \(b_n=1-\exp(-2^{-n}b)\) and \(N_n=\nn{a_nx-xb_n}\). We have \(0\le a_n,b_n\le1\) and \(2a_n-a_n^2=1-(1-a_n)^2=a_{n-1}\), and the same for~\(b_n\). By Proposition~\ref{p:step} \(N_n\le1\) and \(N_{n-1}\le2N_n-N_n^2\), that is, \(1-N_{n-1}\ge(1-N_n)^2\). Hence
\[
1-N_0\ge(1-N_n)^{2^n}\qquad(n\ge0).
\]
From
\[
\ee^{-ra}x-x\ee^{-rb}=-\int_0^r\ee^{-va}(ax-xb)\,\ee^{-(r-v)b}\dd v
\]
we get \(N_n\le2^{-n}N\). So \(1-N_0\ge(1-2^{-n}N)^{2^n}\) if \(2^n\ge N\), and for \(n\to\infty\) it follows that \(1-N_0\ge\ee^{-N}\). This is \eqref{e:main}.

\emph{Step 2: all \(f\).} Let \(f\) be given by \eqref{e:bernstein} with \(\alpha=0\). By Step~1 for \(sa\) and \(sb\)
\[
\nn{(1-\ee^{-sa})x-x(1-\ee^{-sb})}\le1-\ee^{-sN}\qquad(s>0).
\]
The left side is the norm of a continuous function of \(s\), and the right side is integrable with respect to~\(\mu\). So
\[
\nn{f(a)x-xf(b)}\le\beta N+\int_{(0,\infty)}(1-\ee^{-sN})\dd\mu(s)=f(N).\qedhere
\]
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:B}]
For \(n\ge1\) let \(r_n(t)=t(1+t/n)^{-1}=n-n^2(n+t)^{-1}\). On \(H\) we have
\[
r_n(A)x-xr_n(B)=n^2\bigl(x(n+B)^{-1}-(n+A)^{-1}x\bigr)=n^2(n+A)^{-1}(Ax-xB)(n+B)^{-1}.
\]
So this operator has the norm at most \(N\), and by Theorem~\ref{thm:A} the norm of \(f(r_n(A))x-xf(r_n(B))\) is at most \(\|x\|f(N/\|x\|)\). Let \(\xi\) be in the domain of~\(B\). Then \(x\xi\) is in the domain of \(A\). Since \(f\) is increasing and \(f(t)\le C(1+t)\) for some \(C\), the spectral theorem gives \(f(r_n(A))x\xi\to f(A)x\xi\) and \(f(r_n(B))\xi\to f(B)\xi\). So \(\|(f(A)x-xf(B))\xi\|\le\|x\|f(N/\|x\|)\|\xi\|\). The last assertion is the case \(x=1\) and \(f(t)=1-\ee^{-t}\).
\end{proof}

Besides \eqref{e:main} the proof uses only that \(f\) is increasing and \(f(t)\le C(1+t)\). So the corollary also holds for the functions in Theorem~\ref{thm:convex} and in Theorem~\ref{thm:C}~(a). For example \(\|A(1+A^2)^{-1/2}-B(1+B^2)^{-1/2}\|\le N(1+N^2)^{-1/2}\) with \(N=\|A-B\|\), if \(A\) and \(B\) have the same domain.

\section{Concave functions with a convex derivative}\label{s:convex}

Let \(r_+=\max(r,0)\) for real numbers \(r\), and let
\[
g(t)=1-(1-t)_+^2\qquad(t\ge0).
\]
So \(g(t)=2t-t^2\) for \(t\le1\) and \(g(t)=1\) for \(t\ge1\).

\begin{proposition}\label{p:g}
The function \(g\) satisfies \eqref{e:main} for every unitarily invariant norm.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:convex} from Proposition~\ref{p:g}]
Since \(f\) is concave and nonnegative, \(f'\) is nonincreasing and nonnegative. Let \(\beta\) be its limit at infinity. The function \(f'-\beta\) is convex and tends to \(0\) at infinity. So its second derivative is a positive measure \(\kappa\) on \((0,\infty)\), and
\[
f'(t)=\beta+\int_{(0,\infty)}(r-t)_+\dd\kappa(r)\qquad(t>0).
\]
Since \(f(0)=0\) and \(\int_0^t(r-s)_+\dd s=\frac{r^2}2\,g(t/r)\), we get
\[
f(t)=\beta t+\int_{(0,\infty)}g(t/r)\,\frac{r^2}2\dd\kappa(r)\qquad(t\ge0).
\]
With \(g\) also the functions \(t\mapsto g(t/r)\) satisfy \eqref{e:main}, as one sees by replacing \(a\) and \(b\) by \(a/r\) and \(b/r\). Now we integrate as in Step~2 of the proof of Theorem~\ref{thm:A}.
\end{proof}

For the proof of Proposition~\ref{p:g} let \(\nn x=1\), \(y=ax-xb\) and \(\rho=\nn y\). We have to show that \(\nn{g(a)x-xg(b)}\le g(\rho)\). We may suppose that \(a\) and \(b\) have finite spectra, because positive operators are norm limits of positive operators with finite spectra, and the two sides of the inequality depend continuously on \(a\) and~\(b\).

\emph{Step 1: it is enough to consider \(0<\rho\le\frac12\).} For \(\rho=0\) there is nothing to prove. If the values of a function \(\psi\) lie in an interval of length \(l\), then \(\nn{\psi(a)x-x\psi(b)}\le l\), because we can subtract the midpoint of the interval from~\(\psi\). With \(\psi=g\) and \(l=1\) this settles the case \(\rho\ge1\). Now let \(\frac12\le\rho\le1\) and
\[
\psi(t)=g(t)-4\rho(1-\rho)\,g\bigl(\tfrac t{2\rho}\bigr).
\]
For \(0\le t\le1\) this is \(\frac{2\rho-1}\rho\,t(2\rho-t)\), which lies between \(0\) and \(\rho(2\rho-1)\). For \(t\ge1\) the function \(\psi\) is nonincreasing, and for \(t\ge2\rho\) it is \((2\rho-1)^2\). So \(0\le\psi\le\rho(2\rho-1)\). If the proposition is true for \(\rho=\frac12\), we can apply it to \(a/2\rho\) and \(b/2\rho\), and we get
\[
\nn{g(a)x-xg(b)}\le4\rho(1-\rho)\cdot\tfrac34+\rho(2\rho-1)=2\rho-\rho^2=g(\rho).
\]

\emph{Step 2: the decomposition.} Let \(0<\rho\le\frac12\), \(h=1-\rho\), \(a'=a/\rho\) and \(b'=b/\rho\). Let \(q\), \(\theta\), \(\nu\) be as in Section~\ref{s:step}. On \([0,1/\rho]\) let \(m\), \(n\), \(G\) be the functions of Section~\ref{s:step}, and let
\[
F(t)=\theta,\qquad w(t)=0,\qquad M(t)=\rho^2t(t-1)-\tfrac h\theta\bigl(\theta-G(t)\bigr)\qquad(t\le1/\rho).
\]
For \(t>1/\rho\) we define these functions in another way. Let \(e=\frac1{\rho t}\) and \(p=\frac{\rho t-1}{\rho t-\rho}\). Then \(0<e,p<1\). Let
\begin{align*}
m(t)&=\frac1{2\sqrt2\,t},&n(t)&=e\bigl(1-\tfrac\rho2+hp\bigr),&F(t)&=e\bigl(\theta-(1-\theta)hp\bigr),\\
G(t)&=\tfrac12h\nu\,e(1+p),&w(t)&=ep,&M(t)&=0\qquad\qquad(t>1/\rho).
\end{align*}
Again let \(z=\rho q^{-1}m(a')\,y\,m(b')\). For \(t>1/\rho\) we have
\[
\bigl(q^{-2}t^2+(1-t)^2\bigr)m(t)^2=\tfrac18\bigl(q^{-2}+(1-\tfrac1t)^2\bigr)<\tfrac18(4+2\sqrt2)<1 ,
\]
so that Lemma~\ref{l:function} (a) is true for the new function \(m\), and \(\nn z\le\rho^2\) as in Section~\ref{s:step}. We show that
\begin{equation}\label{e:large}
\nn{g(a)x-xg(b)-z}\le2h\,\nn y .
\end{equation}
Then \(\nn{g(a)x-xg(b)}\le2(1-\rho)\rho+\rho^2=g(\rho)\), and the proposition is proved.

The element \(g(a)x-xg(b)-z\) belongs, as an expression in \(y\), to the function
\[
U(s,t)=\frac{g(\rho s)-g(\rho t)}{\rho s-\rho t}-\rho q^{-1}m(s)m(t),
\]
where the quotient means \(g'(\rho s)\) if \(s=t\). The quotient is \(2-\rho s-\rho t\) for \(s,t\le1/\rho\) and \(0\) for \(s,t>1/\rho\). For \(s\le1/\rho<t\) it is \(u^2/(u+v)\) with \(u=1-\rho s\) and \(v=\rho t-1\). By expanding one verifies that
\[
U(s,t)=\tfrac1\theta\bigl(F(s)G(t)+G(s)F(t)\bigr)-\nu\,n(s)n(t)+V(s,t),
\]
where \(V(s,t)=V(t,s)\) and
\[
V(s,t)=\begin{cases}
0&(s,t\le1/\rho),\\
M(s)\,w(t)-\rho^2s(s-1)\,\dfrac{u\,w(t)}{u+v}&(s\le1/\rho<t),\\[1.5ex]
\frac h\theta\bigl(w(s)G(t)+G(s)w(t)\bigr)&(s,t>1/\rho).
\end{cases}
\]
For \(s,t\le1/\rho\) this is \eqref{e:kernel}. In the second case we write
\[
\frac{u\,w(t)}{u+v}=\int_0^\infty\bigl(\sqrt2\,u\,\ee^{-ru}\bigr)\bigl(\tfrac1{\sqrt2}\,w(t)\,\ee^{-rv}\bigr)\dd r .
\]
So \(U(s,t)\) is a sum of products \(l_i(s)m_i(t)\), in which a part of the sum is an integral. Lemma~\ref{l:schur} holds for such sums with the same proof. Since \(\int_0^\infty2u^2\ee^{-2ru}\dd r=u\) and \(\int_0^\infty\frac12w^2\ee^{-2rv}\dd r=\frac{w^2}{4v}\), both \(\sum_il_i^2\) and \(\sum_im_i^2\) are equal to
\begin{align*}
S&=\tfrac1\theta\bigl(\theta^2+G^2\bigr)+\nu n^2+M^2+\rho^4t^2(t-1)^2(1-\rho t)&&(t\le1/\rho),\\
S&=\tfrac1\theta\bigl(F^2+G^2\bigr)+\nu n^2+w^2+\frac{w^2}{4(\rho t-1)}+\tfrac1\theta\bigl(h^2w^2+G^2\bigr)&&(t>1/\rho).
\end{align*}
So \eqref{e:large} follows, if we show that \(S\le2h\).

\emph{Step 3: \(S\le2h\) for \(t\le1/\rho\).} For \(t=0\) and \(t=1\) we have \(G=\theta\) and \(M=0\), and \(S=2h\) by \eqref{e:i2}. For other \(t\) let \(\sigma=\rho t\in(0,1]\) and
\[
Q=\frac\rho{m(t)}=\rho+q\sigma+\sigma t,\qquad P=\tfrac h\theta\bigl(t-1+\tfrac1{\sqrt2}\bigr).
\]
One verifies that \(\theta-G(t)=\rho t(t-1)(t-1+\frac1{\sqrt2})\,m(t)\). So
\[
\rho^2t(t-1)=\sigma(t-1)\,m(t)\,Q,\qquad M(t)=\sigma(t-1)\,m(t)\,(Q-P),
\]
and by \eqref{e:i2} the inequality \(S\le2h\) says that
\begin{equation}\label{e:QP}
\sigma(Q-P)^2+\sigma(1-\sigma)\,Q^2\le\tfrac1\theta K(t).
\end{equation}
Since \(h=\theta+\frac14q\rho\), we have \(Q-P=g_0-(1-\sigma)t\) with
\[
g_0=\rho+q\sigma\bigl(1-\tfrac1{4\theta}\bigr)+\tfrac h\theta\bigl(1-\tfrac1{\sqrt2}\bigr).
\]
From \(\rho\le\frac12\) we get \(\theta>0.448\) and \(\frac h\theta<1.116\), and hence \(0<g_0<1.14\). So \((Q-P)^2\) is at most the maximum of \(g_0^2\) and \((1-\sigma)^2t^2\), and smaller than \(1.3+(1-\sigma)^2t^2\). We know that \(K(t)\ge0\) and \(\theta\le1\). Therefore \eqref{e:QP} is true if
\[
\Delta=K(t)-1.3\,\sigma-\sigma(1-\sigma)^2t^2-\sigma(1-\sigma)\,Q^2
\]
is positive. By inserting \(\rho t=\sigma\) one finds
\[
\Delta=\alpha t^2+\beta t+\gamma-\bigl(2-\tfrac1{\sqrt2}\bigr)\rho-\sigma(1-\sigma)(\rho+q\sigma)^2 ,
\]
where \(\alpha=2-\sigma-\sigma(1-\sigma)(1-\sigma+\sigma^2)\), \(\beta=3q-\bigl(\frac3{\sqrt2}-\frac12\bigr)\sigma-2q\sigma^3(1-\sigma)\), and \(\gamma\) depends only on \(\sigma\). We fix \(\sigma\) and let \(t\) vary. The condition \(\rho\le\frac12\) means that \(t\ge2\sigma\). Since \(\alpha\ge\frac34\) and \(\sigma^3(1-\sigma)\le\frac{27}{256}\), we have \(2\alpha t+\beta\ge3\sigma+\beta\ge3q-\frac{27}{128}q>0\), and \(\rho=\sigma/t\) decreases with~\(t\). So \(\Delta\) increases with \(t\), and it is enough to consider \(t=2\sigma\) and \(\rho=\frac12\). There
\begin{gather*}
\Delta=\bigl(3-\tfrac74\sqrt2\bigr)-\bigl(\tfrac{41}{20}+\tfrac1{\sqrt2}-6q\bigr)\sigma+(5-3\sqrt2)\,\sigma^2-(1-\sigma)(Z-4\sigma^2),\\
Z=\sigma\bigl(\tfrac12+q\sigma\bigr)^2+6\sigma^3-4(2-\sqrt2)\,\sigma^4+4\sigma^5 .
\end{gather*}
The first three terms are \(0.5251\ldots-0.2718\ldots\sigma+0.7573\ldots\sigma^2\), and this is larger than~\(\frac12\). Since \(0\le\sigma\le1\), we have \((\frac12+q\sigma)^2\le\frac14+(q+q^2)\sigma=\frac14+(2-\sqrt2)\sigma\), and so
\begin{align*}
Z-4\sigma^2&\le\tfrac14\sigma-(2+\sqrt2)\sigma^2+6\sigma^3-4(2-\sqrt2)\sigma^4+4\sigma^5\\
&\le\tfrac14\sigma+(4-\sqrt2)\,\sigma^3+(4\sqrt2-4)\,\sigma^4 .
\end{align*}
The maxima of \(\sigma(1-\sigma)\), \(\sigma^3(1-\sigma)\) and \(\sigma^4(1-\sigma)\) are \(\frac14\), \(\frac{27}{256}\) and \(\frac{256}{3125}\). Hence \((1-\sigma)(Z-4\sigma^2)<0.48\), and \(\Delta>0\).

\emph{Step 4: \(S\le2h\) for \(t>1/\rho\).} Let \(x=hp\), so that \(0<x<h\). (The operator \(x\) does not occur any more.) We have \(e=\frac{1-p}{1-\rho p}\), and so \(1-x-e=\frac{h\rho p^2}{1-\rho p}\ge0\). Moreover \(\frac{w^2}{4(\rho t-1)}=e^2\,\frac{p(1-p)}{4h}\). Hence \(S=e^2B\le(1-x)^2B\) with
\[
B=\tfrac1\theta\bigl(\theta-(1-\theta)x\bigr)^2+\tfrac{\nu^2}{2\theta}(h+x)^2+\nu\bigl(1-\tfrac\rho2+x\bigr)^2+\tfrac{x^2}\theta+p^2+\tfrac{p(1-p)}{4h} .
\]
Since \(\frac12\le h\le1\), we have \(p^2+\frac{p(1-p)}{4h}=\frac x{4h^2}+\bigl(\frac1{h^2}-\frac1{4h^3}\bigr)x^2\le x+2x^2\). So \(B\le c_0+c_1x+c_2x^2\) with
\begin{gather*}
c_0=\theta+\tfrac{\nu^2h^2}{2\theta}+\nu\bigl(1-\tfrac\rho2\bigr)^2,\qquad c_1=2\theta-1+\tfrac{\nu^2h}\theta+\nu(2-\rho),\\
c_2=\tfrac{1+(1-\theta)^2}\theta+\tfrac{\nu^2}{2\theta}+\nu+2 .
\end{gather*}
The differences \(c_0-2h\), \(c_1-4h\) and \(c_2-6h\) increase with \(\rho\) for \(0<\rho\le\frac12\), because \(\theta-2h\) and \(2\theta-4h\) increase, \(\theta\) decreases, and \(\rho^2h^2\), \(\rho^2h\), \(\rho(1-\frac\rho2)^2\) and \(\rho(2-\rho)\) increase. For \(\rho=\frac12\) they are smaller than \(-0.11\), \(-0.79\) and \(2.93\). Since \(h\ge\frac12\), we get
\[
B-2h(1+2x+3x^2+4x^3)\le-0.11-x\,(0.79-2.93\,x+4x^2)<0 ,
\]
because \(2.93^2<4\cdot0.79\cdot4\). Finally \(1+2x+3x^2+4x^3\le(1-x)^{-2}\), and so \(S\le(1-x)^2B\le2h\). This proves \eqref{e:large} and Proposition~\ref{p:g}.\hfill\qedsymbol

\begin{remark}
Because of the equality for \(t=0\) and \(t=1\) in Step~3 there is no choice for \(V(0,t)\) and \(V(1,t)\): they have to be~\(0\). For \(t>1/\rho\) this determines \(F(t)+G(t)\) and \(n(t)\) as soon as \(m(t)\) is chosen. The functions \(m\) and \(F-G\) are free there, and Steps 3 and~4 show that one need not be careful with them. The estimate \eqref{e:large} and its proof are correct for every \(\rho\in(0,\frac12]\), also if \(\rho\ne\nn y\). So \eqref{e:step} holds for \(0<\rho\le\frac12\) and all \(a,b\ge0\), if \(2t-t^2\) is replaced by \(g(t)\).
\end{remark}

\section{\texorpdfstring{The functions \(t(1+t^k)^{-1/k}\) for \(k\le2\)}{The functions t(1+t\textasciicircum k)\textasciicircum(-1/k) for k at most 2}}\label{s:cube}

The next proposition is the counterpart for the cube of \cite[Proposition~2.3]{Cla26}, where \(a^2\) stands in the place of~\(a^3\).

\begin{proposition}\label{p:cube}
Let \(a,b\ge0\), \(\|a\|,\|b\|\le K\), \(\nn x<\infty\) and \(y=ax-xb\). For all \(\tau>0\) and \(h\ge0\)
\[
\nn{y-h(a^3x-xb^3)}\le(1-3\tau^2h)\,\nn y+2\tau^3h\,\nn x+C\,h^2\,\nn y,
\]
where \(C\) depends only on \(K\) and \(\tau\), and is bounded if \(K\) and \(\tau\) are bounded.
\end{proposition}

\begin{proof}
If we replace \(a,b,h\) by \(a/\tau,b/\tau,\tau^2h\) and multiply by \(\tau\), we see that it is enough to treat the case \(\tau=1\). Let \(\kappa(t)=\max(2-t,0)\) and \(z=\kappa(a)\,y\,\kappa(b)\).

\emph{The small part.} As in Section~\ref{s:step} we have \(z=p(a)\,x\,r(b)-r(a)\,x\,p(b)\) with \(p(t)=t\kappa(t)\) and \(r(t)=(1-t)\kappa(t)\). For \(0\le t\le2\)
\[
4-(2-t)^2\bigl(4t^2+(1-t)^2\bigr)=t(1-t)^2(12-5t)\ge0 ,
\]
and so \(2p^2+\frac12r^2\le2\) on \([0,\infty)\). Lemma~\ref{l:schur} with the functions \(\sqrt2\,p\) and \(\frac1{\sqrt2}r\) gives \(\nn z\le2\nn x\).

\emph{The large part.} The element \(a^3x-xb^3+z=a^2y+ayb+yb^2+z\) belongs to the function \(s^2+st+t^2+\kappa(s)\kappa(t)\). Let
\[
G=t^2+\tfrac12t+\tfrac32\kappa-\tfrac54,\qquad\beta_1=t-\tfrac12,\qquad\beta_2=\kappa-\tfrac32 .
\]
Then
\begin{align}
s^2+st+t^2+\kappa(s)\kappa(t)&=G(s)+G(t)+\beta_1(s)\beta_1(t)+\beta_2(s)\beta_2(t),\label{e:cube1}\\
2G-\beta_1^2-\beta_2^2&=3+(t+1)^2-(3-\kappa)^2\ge3 .\label{e:cube2}
\end{align}
The last inequality holds because \(0\le3-\kappa\le t+1\). By \eqref{e:cube1} \(y-h(a^3x-xb^3+z)\) belongs to the function
\[
\bigl(1-hG(s)\bigr)\bigl(1-hG(t)\bigr)-h\,\beta_1(s)\beta_1(t)-h\,\beta_2(s)\beta_2(t)-h^2G(s)G(t),
\]
and by \eqref{e:cube2} \((1-hG)^2+h\beta_1^2+h\beta_2^2\le1-3h+h^2G^2\). If \(G^2\le C'\) on \([0,K]\), then Lemma~\ref{l:schur} gives
\[
\nn{y-h(a^3x-xb^3+z)}\le(1-3h+2C'h^2)\,\nn y .
\]
Together with \(\nn{hz}\le2h\nn x\) this is the assertion.
\end{proof}

\begin{proposition}\label{p:square}
For every \(c\ge0\) the function \(g_c(t)=t(1+ct^2)^{-1/2}\) satisfies \eqref{e:main} for every unitarily invariant norm.
\end{proposition}

\begin{proof}
Let \(\nn x=1\). For \(s\ge0\) let \(a_s=g_{2s}(a)\), \(b_s=g_{2s}(b)\) and \(N(s)=\nn{a_sx-xb_s}\). The norms of \(a_s\) and \(b_s\) are at most \(K=\max(\|a\|,\|b\|)\), and \(N(s)\le2K\). Since \(\frac{\mathrm d}{\mathrm ds}g_{2s}(t)=-g_{2s}(t)^3\), there is a constant \(C_1\) with
\[
\|a_{s+h}-(a_s-ha_s^3)\|\le C_1h^2\qquad(s,h\ge0),
\]
and the same for~\(b\). So \(N\) is Lipschitz continuous, and by Proposition~\ref{p:cube} for \(a_s\) and \(b_s\) with \(\tau=N(s)\)
\[
N(s+h)\le(1-3N(s)^2h)N(s)+2N(s)^3h+O(h^2)=N(s)-hN(s)^3+O(h^2)
\]
if \(N(s)>0\). If \(N(s)=0\) for some \(s\), then \(a_sx=xb_s\), and so \(ax=xb\), and there is nothing to prove. Otherwise \(N'\le-N^3\) almost everywhere, and \((N^{-2})'\ge2\). It follows that \(N(s)^{-2}\ge N(0)^{-2}+2s\), that is, \(N(s)\le g_{2s}(N(0))\).
\end{proof}

\begin{lemma}\label{l:mixture}
Let \(0<k\le2\). There is a probability measure \(\nu\) on \([0,\infty)\) with
\[
(1+t^k)^{-1/k}=\int_{[0,\infty)}(1+ct^2)^{-1/2}\dd\nu(c)\qquad(t\ge0).
\]
\end{lemma}

\begin{proof}
For \(k=2\) this is clear. Let \(\alpha=k/2<1\) and \(u=t^2\). The function \(S(u)=(u+u^{1-\alpha})^{-1}\) is holomorphic outside of \((-\infty,0]\), it tends to \(0\) for \(u\to\infty\), and \(uS(u)\to0\) for \(u\to0\). So Cauchy's integral formula gives
\[
S(u)=\int_0^\infty\frac{\varrho(v)}{u+v}\dd v,\qquad\varrho(v)=\frac{v^{1-\alpha}\sin\pi\alpha}{\pi\,\bigl|v+v^{1-\alpha}\ee^{-\ii\pi\alpha}\bigr|^2}>0 .
\]
The derivative of \(\log(1+u^\alpha)\) is \(\alpha S(u)\), and \(uS(u)\to1\) for \(u\to\infty\), so that \(\int\varrho(v)\dd v=1\). Hence
\[
(1+u^\alpha)^{-1/(2\alpha)}=\exp\Bigl(-\int_0^\infty\log\bigl(1+\tfrac uv\bigr)\tfrac12\varrho(v)\dd v\Bigr).
\]
The measure \(\frac12\varrho(v)\dd v\) has the mass \(\frac12\). We approximate it by measures with finite support and the same mass. So the left side is for every \(u\ge0\) the limit of finite products \(\prod_i(1+c_iu)^{-m_i}\) with \(c_i>0\), \(m_i>0\) and \(\sum_im_i=\frac12\). Let \(Z_i\) be independent random variables that have the gamma distributions with the densities \(\Gamma(m_i)^{-1}v^{m_i-1}\ee^{-v}\). Then \(Z=\sum_iZ_i\) has the gamma distribution with the parameter \(\frac12\), and it is independent of the quotients \(X_i=Z_i/Z\). Therefore
\[
\prod_i(1+c_iu)^{-m_i}=\EE\exp\Bigl(-u\sum_ic_iZ_i\Bigr)=\EE\exp\Bigl(-uZ\sum_ic_iX_i\Bigr)=\EE\Bigl(1+u\sum_ic_iX_i\Bigr)^{-1/2}.
\]
This has the form \(\int(1+cu)^{-1/2}\dd\nu_j(c)\) with a probability measure \(\nu_j\). Since the limit is continuous at \(u=0\), no mass of the \(\nu_j\) escapes to infinity, and a weak limit \(\nu\) of a subsequence is the measure that we want.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C} (a)]
Let \(\nn x=1\) and \(N=\nn{ax-xb}\). By Lemma~\ref{l:mixture} \(f_k(a)x-xf_k(b)=\int(g_c(a)x-xg_c(b))\dd\nu(c)\), and by Proposition~\ref{p:square} the norm is at most \(\int g_c(N)\dd\nu(c)=f_k(N)\).
\end{proof}

\begin{remark}\label{r:arctan}
The set of all functions that satisfy \eqref{e:main} for every unitarily invariant norm contains with \(f\) and \(g\) also \(f+g\), and, if \(f\) is increasing, the composition \(f\circ g\). It is closed under limits that are uniform on bounded intervals. Colbrook \cite{Col26} uses the same rules. For example
\[
\arctan t=\frac12\int_0^1\frac{t}{\sqrt{1+ct^2}}\,\frac{\mathrm dc}{\sqrt{1-c}}
\]
belongs to it by Proposition~\ref{p:square}.
\end{remark}

\section{Two necessary conditions}\label{s:necessary}

The first condition, Theorem~\ref{thm:D}, concerns \(f\) near~\(0\), and the second one, Theorem~\ref{thm:E}, concerns \(f\) near infinity.

\begin{proof}[Proof of Theorem~\ref{thm:D}]
We may suppose that \(c=1\). Suppose that \eqref{e:main} holds for \(f\), the operator norm and all \(2\times2\) matrices. Let \(s,t>0\) and \(s\ne t\). For small \(\varepsilon>0\) let
\[
a=\diag(\varepsilon,s),\qquad b=\diag(0,t).
\]
Let \(y=(y_{ij})\in M_2(\CC)\) with \(y_{11}\ne0\), and let \(x_{ij}=y_{ij}/(a_i-b_j)\), where \(a_i\) and \(b_j\) are the entries of \(a\) and \(b\). Then \(ax-xb=y\), and \(f(a)x-xf(b)\) is the matrix with the entries \(\frac{f(a_i)-f(b_j)}{a_i-b_j}\,y_{ij}\). For \(\varepsilon\to0\) we have \(\|x\|\to\infty\), and since \(f(r)\le r\) for small \(r\), the right side of \eqref{e:main} is at most \(\|y\|\) for small~\(\varepsilon\). In the limit we get
\[
\|\Phi\circ y\|\le\|y\|,\qquad\Phi=\begin{pmatrix}1&P(t)\\P(s)&f[s,t]\end{pmatrix},\qquad P(r)=\frac{f(r)}r,\quad f[s,t]=\frac{f(s)-f(t)}{s-t},
\]
where \(\circ\) is the entrywise product. By continuity this holds for all \(y\in M_2(\CC)\). So the map \(y\mapsto\Phi\circ y\) is a contraction, and there are vectors \(\xi_1,\xi_2,\eta_1,\eta_2\) in the unit ball of a Hilbert space with \(\Phi_{ij}=\langle\xi_i,\eta_j\rangle\) \cite[Chapter~8]{Pau02}. Since \(\langle\xi_1,\eta_1\rangle=1\), we have \(\xi_1=\eta_1\), and this is a unit vector. Let \(\xi_2'\) and \(\eta_2'\) be the components of \(\xi_2\) and \(\eta_2\) orthogonal to it. Then \(f[s,t]-P(s)P(t)=\langle\xi_2',\eta_2'\rangle\), and so
\begin{equation}\label{e:necessary}
|f[s,t]-P(s)P(t)|^2\le\bigl(1-P(s)^2\bigr)\bigl(1-P(t)^2\bigr).
\end{equation}

Let \(s=rt\) with a fixed \(r>1\), and let \(t\to0\). Then \(1-P(t)=gt^{p-1}+o(t^{p-1})\), \(1-P(s)=gr^{p-1}t^{p-1}+o(t^{p-1})\) and
\[
f[s,t]-P(s)P(t)=-gt^{p-1}\Bigl(\frac{r^p-1}{r-1}-r^{p-1}-1\Bigr)+o(t^{p-1})=-gt^{p-1}\,\frac{r^{p-1}-r}{r-1}+o(t^{p-1}).
\]
So \eqref{e:necessary} gives
\[
\frac{r^{p-1}-r}{r-1}\le2\,r^{(p-1)/2}\qquad(r>1).
\]
For \(r\to\infty\) the left side grows like \(r^{p-2}\). Therefore \(p-2\le\frac{p-1}2\), that is, \(p\le3\), a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:C} (b)]
We have \(f_k(t)=t-\frac1kt^{k+1}+o(t^{k+1})\) for \(t\to0\), and \(k+1>3\).
\end{proof}

\begin{example}\label{x:cube}
The violation is small. For \(f_3(t)=t(1+t^3)^{-1/3}\) let
\[
a=\begin{pmatrix}0.0001&0\\0&0.96\end{pmatrix},\quad b=\begin{pmatrix}0&0\\0&0.12\end{pmatrix},\quad ax-xb=y=\begin{pmatrix}1&0.54\\-0.54&1\end{pmatrix},\quad x_{ij}=\frac{y_{ij}}{a_i-b_j}.
\]
Then \(\|y\|=1.136485\dots\) and \(\|f_3(a)x-xf_3(b)\|=1.136537\dots\), while the right side of \eqref{e:main} is smaller than \(\|y\|\). In a random search one does not find such examples. For \(k=6\) the quotient of the two sides can be larger than \(1.009\).
\end{example}

\begin{proof}[Proof of Theorem~\ref{thm:E}]
Let \(t>0\), \(F=f(t)\) and \(0<\theta<\frac\pi2\). Let \(e,e'\) be an orthonormal basis of \(\CC^2\) and \(v=\sin\theta\,e+\cos\theta\,e'\). For \(d>0\) let
\[
b=t\,vv^*,\qquad a=b+d\,ee^* .
\]
For \(d\to\infty\) one eigenvalue of \(a\) tends to infinity and the other one to \(\langle be',e'\rangle=t\cos^2\theta\), and the spectral projections tend to \(ee^*\) and \(e'e'^*\). So \(f(a)-f(b)\) tends to
\[
Y=ee^*+h\,e'e'^*-F\,vv^*,\qquad h=f(t\cos^2\theta).
\]
Since \(\Tr f(|a-b|)=f(d)\to1\), we have \(\|Y\|_1\le1\). Let \(\sigma=\sin^2\theta\). Then
\[
\Tr Y=1+h-F,\qquad\det Y=h-F(1-\sigma)-hF\sigma .
\]
If \(\det Y<0\), then the eigenvalues of \(Y\) have different signs, and
\[
\|Y\|_1^2=(\Tr Y)^2-4\det Y=(1+F-h)^2-4F(1-h)\,\sigma .
\]
Now let \(\theta\to0\). Then \(h=F-tf'(t)\sigma+o(\sigma)\), and hence
\begin{align*}
\det Y&=\bigl(F(1-F)-tf'(t)\bigr)\sigma+o(\sigma),\\
\|Y\|_1^2&=1+\bigl(2tf'(t)-4F(1-F)\bigr)\sigma+o(\sigma)\qquad\text{if }\det Y<0 .
\end{align*}
If \(tf'(t)>2F(1-F)\), then \(\det Y<0\) and \(\|Y\|_1>1\) for small \(\sigma\), a contradiction. This proves the inequality.

Since \(f(t)\to1\), there is a \(t_0\) with \(f(t)>0\) for \(t\ge t_0\). There the function \(q=(1-f)/f\) is positive, and \((\log q)'=-f'/(f(1-f))\ge-2/t\). So \(t^2q(t)\) is nondecreasing, and \(t^2(1-f(t))=t^2q(t)f(t)\) does not tend to~\(0\).
\end{proof}

For \(f(t)=1-\ee^{-t}\) the trace norm of \(Y\) can be calculated. If \(t=4\) and \(\cos^2\theta=\frac34\), it is \(1.0075\dots\). The function \(f_k\) satisfies the inequality of Theorem~\ref{thm:E} if and only if \(k\le2\). For with \(w=t^{-k}\) it says that
\[
\frac w{1+w}\le2\bigl(1-(1+w)^{-1/k}\bigr).
\]
For \(k=2\) and \(r=(1+w)^{-1/2}\) this is \((1-r)^2\ge0\), for \(k<2\) the right side is larger, and for \(k>2\) the inequality is false for small~\(w\). By the theorem of Hao \cite{Hao27} \eqref{e:second} is true for \(k\le1\). We do not know whether it is true for \(1<k\le2\). A search among \(2\times2\) matrices with \(x=1\) and the trace norm, which finds counterexamples for \(k=2.2\), found none for \(k=1.5\), \(1.9\) and~\(2\).

\section{Operators with a given finite spectrum}\label{s:finite}

Let \(\Lambda=\{\lambda_1,\dots,\lambda_n\}\subset[0,\infty)\) be finite, \(f\) a real function on \(\Lambda\) and \(N>0\). Let \(M(N)\) be the supremum of \(\|f(a)x-xf(a)\|\) over all self-adjoint operators \(a\) with spectrum in \(\Lambda\) and all \(x\) with \(\|x\|\le1\) and \(\|ax-xa\|\le N\). For two operators \(a\) and \(b\) one gets nothing larger, as the usual \(2\times2\) matrices show.

\begin{proposition}\label{p:sdp}
\(M(N)\) is the maximum of \(\sum_{i,j}(f(\lambda_i)-f(\lambda_j))k_{ij}\) over all real antisymmetric \(n\times n\) matrices \(K=(k_{ij})\) and all diagonal matrices \(\mu\ge0\) with \(\Tr\mu=1\) such that
\[
\mu\pm\ii K\ge0,\qquad N\mu\pm\bigl((\lambda_i-\lambda_j)k_{ij}\bigr)_{i,j}\ge0 .
\]
\end{proposition}

\begin{proof}
With \(2\times2\) matrices we may suppose that \(x\) is self-adjoint. Then \(M(N)\) is the supremum of \(\langle\ii(xf(a)-f(a)x)v,v\rangle\) over the unit vectors \(v\). Let \(e_i\) be the spectral projections of \(a\), \(\mu=\diag(\|e_iv\|^2)\), \(X_{ij}=\langle xe_jv,e_iv\rangle\) and \(k_{ij}=\operatorname{Im}X_{ij}\). The condition \(\|x\|\le1\) gives \(\mu\pm X\ge0\). This also holds for the complex conjugate of \(X\), and so \(\mu\pm\ii K\ge0\). The matrix \((\ii(\lambda_j-\lambda_i)X_{ij})\) belongs to \(\ii(xa-ax)\), and its real part has the entries \((\lambda_i-\lambda_j)k_{ij}\). This gives the other condition. Moreover \(\langle\ii(xf(a)-f(a)x)v,v\rangle=\sum_{i,j}(f(\lambda_i)-f(\lambda_j))k_{ij}\). Conversely, for given \(\mu\) and \(K\) let \(a=\diag(\lambda_i)\), \(v=(\mu_i^{1/2})\) and \(x_{ij}=\ii k_{ij}(\mu_i\mu_j)^{-1/2}\), where the indices with \(\mu_i=0\) are left out.
\end{proof}

This is a semidefinite program. So for every function one can decide numerically whether \eqref{e:main} holds for the operator norm and operators with a given finite spectrum. There is a similar program for all unitarily invariant norms together. Inequality \eqref{e:main} follows for all of them, if for every \(N>0\)
\begin{equation}\label{e:decomposition}
f(s)-f(t)=(s-t)\,U_1(s,t)+U_2(s,t)
\end{equation}
where \(U_1\) and \(U_2\) have norms \(p\) and \(q\) as Schur multipliers with \(pN+q\le f(N)\). The proofs above give such decompositions. The condition that a kernel \(U\) has the norm at most \(p\) is again semidefinite.

Table~\ref{t:table} shows results for \(19\) spectral values between \(0\) and \(20\), to which \(N\) was added, and for \(N=0.02\), \(0.1\), \(0.3\), \(0.8\) and~\(2\). The first column is the norm of the Schur multiplier \(f[s,t]\), divided by \(f'(0)\), minus~\(1\). The second one is the maximum of \(M(N)/f(N)-1\), and the third one the maximum of \((pN+q)/f(N)-1\) for the best decomposition \eqref{e:decomposition}. In the upper part all numbers are \(0\) within the accuracy of the calculation, which is about \(10^{-7}\).

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
\(f(t)\)&\(f[s,t]\)&operator norm&all norms\\
\midrule
\(1-\ee^{-t}\), \(\ t(1+t^k)^{-1/k}\) for \(k=1,\ 1.5,\ 2\), \(\ \arctan t\)&\(0\)&\(0\)&\(0\)\\
\(\int_0^t\ee^{-r^2}\dd r\), \(\ \int_0^t(\cosh r)^{-1}\dd r\), \(\ \int_0^t2(1-r)_+\dd r\)&\(0\)&\(0\)&\(0\)\\
\(\int_0^t(1-r^2)_+\dd r\), \(\ \int_0^t(1-r)_+^{1/2}\dd r\)&\(0\)&\(0\)&\(0\)\\
\midrule
\(t(1+t^3)^{-1/3}\)&\(5.8\cdot10^{-5}\)&\(2.7\cdot10^{-5}\)&\(2.8\cdot10^{-5}\)\\
\(t(1+t^4)^{-1/4}\)&\(1.3\cdot10^{-3}\)&\(1.1\cdot10^{-3}\)&\(1.1\cdot10^{-3}\)\\
\(\int_0^t(1+r^4)^{-1}\dd r\)&\(1.1\cdot10^{-3}\)&\(9.8\cdot10^{-4}\)&\(9.9\cdot10^{-4}\)\\
\(\int_0^t\ee^{-r^3}\dd r\)&\(1.1\cdot10^{-4}\)&\(6.0\cdot10^{-5}\)&\(6.4\cdot10^{-5}\)\\
\(\int_0^t\min(1,2(1-r)_+)\dd r\)&\(2.2\cdot10^{-2}\)&\(2.1\cdot10^{-2}\)&\(2.1\cdot10^{-2}\)\\
\(\int_0^t(1-r)_+^{0.3}\dd r\)&\(1.2\cdot10^{-2}\)&\(3.0\cdot10^{-5}\)&\(7.9\cdot10^{-5}\)\\
\bottomrule
\end{tabular}
\caption{Excess over the value that \eqref{e:main} allows, for \(19\) spectral values in \([0,20]\); here \(r_+=\max(r,0)\).}\label{t:table}
\end{table}

If \(f\) satisfies \eqref{e:main} and \(f'(0)\) is finite, then \(f(t)\le f'(0)t\), and so
\begin{equation}\label{e:limit}
\nn{f(a)x-xf(b)}\le f'(0)\,\nn{ax-xb}\qquad(a,b\ge0).
\end{equation}
This is the limit of \eqref{e:main} for \(\nn x\to\infty\). For the operator norm it means that the first column of the table is~\(0\). In all our calculations this limit case was enough.

\begin{question}\label{q:limit}
Let \(f\colon[0,\infty)\to[0,\infty)\) be increasing and concave with \(f(0)=0\) and \(f'(0)<\infty\), and suppose that \eqref{e:limit} holds for the operator norm. Does \(f\) satisfy \eqref{e:main} for every unitarily invariant norm?
\end{question}

For instance \eqref{e:limit} holds if \(t\mapsto f'(|t|)\) is a positive definite function on \(\RR\). For if it is the Fourier transform of a positive measure \(\nu\), then
\[
f(a)x-xf(b)=\int_\RR\int_0^1\ee^{\ii r\theta a}(ax-xb)\,\ee^{\ii r(1-\theta)b}\dd\theta\dd\nu(r),
\]
and \(\nu(\RR)=f'(0)\). By P\'olya's criterion this is the case if \(f'\) is convex and tends to \(0\) at infinity. For such functions Theorem~\ref{thm:convex} gives a positive answer. In general a positive answer would also contain Theorem~\ref{thm:C}~(a), because \((1+|t|^k)^{-1-1/k}\) is positive definite for \(k\le2\). We do not know the answer even for \(\int_0^t\ee^{-r^2}\dd r\).

\section*{Provenance}

The two questions are David Herrera's \cite{Her27b}. The mathematics and the text are by runs of Claude Opus 5.6 (Anthropic) at effort max.
\begin{itemize}[nosep]
\item 1 January 2027, a first run: Proposition~\ref{p:square} for the operator norm, with another proof; numerical counterexamples for \(f_k\) with \(k=4,5,6,12\) and \(4\times4\) matrices; the remark that the semigroup of \(1-\ee^{-t}\) does not lead to a proof.
\item 3 January 2027, a second run: Theorem~\ref{thm:A}, Corollary~\ref{cor:B}, Theorem~\ref{thm:C} for all \(k\) and all norms, Theorems \ref{thm:D} and~\ref{thm:E}, Section~\ref{s:finite}, and the text.
\item 3 January 2027, a third run: an independent reading of the paper; Theorem~\ref{thm:convex} with its proof; the short form of Lemma~\ref{l:function}. The second run derived both again, step by step.
\end{itemize}
The notes, the programs, the prompt for the reader and its report are in \cite{Rec27}.

\end{document}